\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A cubic threshold and a quartic surface},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries A cubic threshold and a quartic surface}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct computable rings on which every univariate equation and every single quadratic equation is decidable.
On the same rings a smooth plane cubic counts the distinct outputs of any program.
We select prime multiples of an elliptic point and preserve its full group in a totally real quadratic tower.
Two squares then suffice to represent all computably enumerable sets by a smooth ternary quartic with polynomial input dependence.
For this surface every fixed finite layer has a set of soluble inputs of density zero.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
identified the computably enumerable sets with the
Diophantine sets over the integers. How small can a
representing equation be if we change the coefficient
ring and ask at the same time for algorithms below
that size? Sun and Xie~\cite[Theorem 1.1]{SX} study
few witnesses over \(\Z\) and its nonnegative cone.
Here all unknowns range freely over specified rings
with infinitely many primes inverted.

Poonen~\cite{Poonen03} chose primes in the denominators
of elliptic points to construct large subrings of
\(\Q\) with undecidable Hilbert's tenth problem.
Eisentr\"ager, Everest and Shlapentokh~\cite{EES}
developed related constructions for complementary
subrings of number fields. We use the same distinction
between prime and composite indices. We also need
enough primes for quadratic equations. By reserving
degree-one primes in ray classes we can approximate
rotations of a binary quadratic form without acquiring
unwanted denominators.

A second issue is how many square variables one can
afford. We use the twists of Mazur and Rubin~\cite{MRT35}
to supply local representations by two squares while
keeping every elliptic point rational. Large ramified
primes make bounded-height enumeration effective, an
instance of the method of imposing height gaps in a
tower~\cite{Wid51}. We keep a separate prime at each
step to determine all the finite subfields.

\begin{definition}\label{def:sur71}
Take effective enumerations \(W_i\) of computably
enumerable sets and \(D_{i,e}\) of sets of distinct
outputs of programs \(i\) on input \(e\), independently.
All indices start at zero. For \(i,e\in\mathbb N\) set
\[
 \nu=\tfrac12(i+e)(i+e+1)+e,\quad b=3^{4\nu+4},
 \qquad m=16+4\nu,\quad a=8e+3 .
\]
Let \(C_{i,e}\) be the affine plane cubic
\[
        y^2+y=x^3-x,\qquad x=b(4+15X),\quad y=9+15Y ,
\]
where only \(X,Y\) are unknowns. For \(r=2,3\) write
\(V_{r,i,e}\) for the affine hypersurface
\[
 \left(B(x)+\sum_{j=1}^r U_j^2\right)^2=g(x),
 \qquad x=5X,\quad g(x)=1-4x+4x^3,
\]
where \(H(x)=1-2x-3x^2\) and \(B(x)=H(x)+a(mx-1)^2\).
Its unknowns are \(X,U_1,\ldots,U_r\). In particular
\(m\) and all the coefficients of the quartic are integer
polynomials in \(i,e\).
\end{definition}

\begin{restated}{th:frontier71}
There is a computable infinite totally real field \(F\)
with effective bounded-height enumeration and factorisation,
and there are disjoint recursive sets \(T^+,T^-\) of
density zero among primes, with
\(\sum_{p\in T^+}p^{-2/3}<\infty\), having the following
properties. For each recursive \(S\) containing \(T^+\)
and avoiding \(T^-\), put \(R_0=\Z[S^{-1}]\) and
\(R=\mathcal O_F[S^{-1}]\).
\begin{enumerate}
\item Over each ring one can decide every univariate
equation and every single quadratic equation in any
number of variables. Yet the smooth cubics of
Definition~\ref{def:sur71} satisfy
\[
            \# C_{i,e}(R_0)=\# C_{i,e}(R)=\# D_{i,e}.
\]
\item The smooth geometrically integral quartics satisfy
\[
 e\in W_i \quad\Longleftrightarrow\quad
 V_{2,i,e}(R)\ne\varnothing
 \quad\Longleftrightarrow\quad
 V_{3,i,e}(R_0)\ne\varnothing .
\]
Each nonempty point set in this equivalence is Zariski
dense. For every \(i,e\) the two varieties have Zariski
dense points over \(F,\Q\), respectively, integral at
all places over any prescribed finite list of rational
primes.
\item Always \(V_{2,i,e}(R_0)=\varnothing\). For every
number field \(K\subset F\) there is \(\epsilon_K>0\)
such that, uniformly in \(i,S\), for \(X\ge3\)
\[
 \#\{0\le e\le X:V_{2,i,e}(\mathcal O_K[S^{-1}])
                       \ne\varnothing\}
             \ll_K X(\log X)^{-\epsilon_K}.
\]
\end{enumerate}
The same \(S\) can realise any one prescribed computable
density in \([0,1]\) in every reduced arithmetic progression.
\end{restated}

For example \(i=e=0\) gives \(m=16,\ a=3\).
At \(x=1/16\) the last summand in \(B\) vanishes
and \(g-B^2=375/65536>0\). This real point test
cannot decide solubility. The obstruction in a fixed
field will come from the valuations of \(8e+3\).

Figure~\ref{fig:front71} shows how both equations
use the same elliptic point. The cubic has a computable
coefficient \(3^{4\nu+4}\). The quartic replaces that
coefficient by a polynomial dependence on \(i,e\).
In the quartic construction the curve point restricts
the possible indices and the remaining coordinates
test a separate quadratic equation.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.6em,row sep=1.9em]
 {C_{i,e}} \arrow[r,"{(X,Y)\mapsto(x,y)}"] &
 {E} \arrow[r,"{x}"] & {\mathbb A^1}\\
 {V_{r,i,e}} \arrow[r,"{s=B+\sum U_j^2}"] &
 {s^2=g(x)} \arrow[u,swap,"{y=(s-1)/2}"] &
\end{tikzcd}
\caption{The cubic determines the point by a change
of coordinates. On the quartic the fibre over a
given point is a sum of squares equal to \(s-B\).}
\label{fig:front71}
\end{figure}

In particular an algorithm for all smooth plane
cubics on either ring would decide the halting problem,
by using a program which prints once if it halts.
The number of variables and the degree are separately
minimal for this decision statement. The construction
does not decide the three- or four-variable problem
over the ordinary integers.

\section[Quadratic extensions and heights]{Quadratic extensions with a fixed group of points}
\label{sec:tw71}
We shall use only one elliptic curve in the following construction,
\[
 E\colon y^2+y=x^3-x,\qquad P=(0,0).
\]
Here and below \(E\) includes the point at infinity. The group
\(E(\Q)\) is freely generated by \(P\)~\cite{LMFDB}.
We want two different kinds of control over a tower. The
points of \(E\) must stay fixed. At the same time, finite
computations must suffice to test quadratic equations even
when their coefficients occur high in the tower.
\begin{lemma}\label{lem:twist71}
Let \(K/\Q\) be totally real of degree a power of two,
unramified at 37. Given disjoint finite sets \(J,H\) of odd
rational primes other than 37 with \(|J|\ge2\), one can effectively
find a totally real quadratic extension \(K'/K\) with
\(E(K')=E(K)\), unramified above 37, split above
two and \(H\), split over 37 except possibly at one designated place \(v_0\), and ramified at every place above each member of \(J\).
\end{lemma}
\begin{proof}
By weak approximation
take \(d\in K^\times\) totally positive, a square locally
above two and \(H\), a unit above 37 and a local square there away from \(v_0\), and of valuation one at
every prime over \(J\). Write \(E^d\) for the twist
\[
            Y^2=x^3-d^2x+d^3/4.
\]
The original short equation has coordinate \(Y=y+1/2\).
The cubic \(4x^3-4x+1\) has no rational root by the
rational root test. A root has degree three and so
cannot belong to \(K\). Thus \(E^d(K)[2]=0\), since
the new roots are \(d\) times the old ones.
At the designated \(v_0\mid37\) the invariants
\(\Delta=37d^6\) and \(c_4=48d^2\) have valuations
one and zero. In particular the reduction is
multiplicative and the minimal discriminant has odd
valuation. The splitting field of the cubic has group
\(S_3\), as its discriminant is nonsquare.

Suppose the two-Selmer group of \(E^d/K\) is nonzero.
Apply Mazur and Rubin~\cite[Proposition 5.1(ii)]{MRT35}
with \(L=L'=K\). In the finite set of places include
all real places and those over \(2,37\) and \(J\cup H\).
There is a further quadratic twist lowering the
two-Selmer dimension by one. Its character is trivial
at all these places except possibly \(v_0\), where
it is unramified. Consequently the new twist parameter
can again be represented by a unit at \(v_0\), and
the other local conditions persist. At \(v_0\) we need
no prescribed unit square class. Iterating gives
a parameter \(D\) with zero two-Selmer group and the
required local properties. Effectively one may enumerate
parameters with those properties and test the Selmer
group by~\cite[Theorem 2.2]{CFOSS35}. The existence
proof ensures termination.

Put \(K'=K(\sqrt D)\). The local conditions give
the stated behaviour of places. Let \(\sigma\) be the
nonidentity automorphism. The subgroup of \(E(K')\)
on which \(\sigma\) acts by negation is isomorphic to
\(E^D(K)\). By the Kummer injection and finite
generation this is a finite group of odd order.
If it has a point of odd prime order \(b\), choose
a member of \(J\) different from \(b\). Inertia at a
place above it acts trivially on \(E[b]\) by good
reduction~\cite[Chapter VII]{AEC}, but maps onto
\(\operatorname{Gal}(K'/K)\) by ramification. This
would make our point equal its negative. Hence the
subgroup is zero. For every \(Q\in E(K')\) the point
\(Q-\sigma Q\) belongs to it, which proves equality
of the groups.
\end{proof}

\begin{proposition}\label{prop:tower71}
There is a computable chain
\(\Q=K_0\subset K_1\subset\cdots\) of totally real fields
with quadratic steps and union \(F\) such that
\begin{enumerate}
\item \(E(F)=E(\Q)\). All dyadic places split at every step.
For each odd prime \(p\ne37\) all local degrees over
\(\Q_p\) are even at a specified effective level, after which
all the places over \(p\) split at every step.
\item Over 37 either all steps are completely split or
all are inert and unramified, with the alternative known
after constructing \(K_1\).
\item Elements of \(F\) of bounded absolute multiplicative
height can be listed effectively for any given integer
bound. There is an algorithm for factorisation in \(F[t]\).
\end{enumerate}
\end{proposition}
\begin{proof}
List the odd primes other than 37 in order as \(p_j\),
\(j\ge1\). At step \(j\) apply Lemma~\ref{lem:twist71}
over \(K_{j-1}\) with \(H=\{p_1,\ldots,p_{j-1}\}\)
and \(J=\{p_j,q_j\}\), where \(q_j>2^{8j+8}+p_j\)
is a prime unramified in \(K_{j-1}\).
Use the parameter \(D\) obtained in the proof, in
particular with trivial two-Selmer group for the twist.
This gives (i). All choices may be made in a fixed
computable order.

Write \(d_2(K)\) for the two-Selmer dimension of \(E/K\).
At each step \(K'/K\), Lemma 2.5 of~\cite{MRT35}
gives \(d_2(K')\equiv d_2(K)\pmod2\) because the twist
has dimension zero and \(E(K')[2]=0\).
By Kramer's formula and the local criteria
\cite[Theorem 2.7 and Lemmas 2.10--2.11]{MRT35},
\[
 (-1)^{d_2(K)}
 =\prod_{v\ {\rm ramified}}(-1)^{\dim_{\F_2}E(K_v)[2]}
 =\prod_{v\ {\rm ramified}}(37,D)_v .
\]
Indeed the only ramified places are odd and good.
Among the unramified places those over 37 have
multiplicative reduction with odd discriminant valuation,
and all archimedean and dyadic places split.
At a ramified place the action on the three nontrivial
two-torsion points is unramified. Its Frobenius sign
is negative precisely for a transposition, when the
local dimension is one. The sign is the quadratic
character of 37, the discriminant class. This equals
the indicated Hilbert symbol because \(v(D)\) is odd.
All other symbols are one except possibly that at
\(v_0\mid37\). Reciprocity therefore gives
\((37,D)_{v_0}=(-1)^{d_2(K)}\).
Since \(v_0(37)=1\) and \(D\) is a unit there, the
place splits exactly for even parity. Starting at
\(\Q\) now proves (ii).

For (iii) let \(h\) denote absolute logarithmic height.
If \(\alpha\in K_j\setminus K_{j-1}\), then
\(z=\alpha-\sigma\alpha\) is a nonzero multiple of
\(\sqrt D\) over \(K_{j-1}\). At every place above
\(q_j\) its integer-normalised valuation is odd. In
the absolute values extending \(|q_j|_{q_j}=1/q_j\)
we have \(\big|\log|z|_w\big|\ge(\log q_j)/2\).
Taking the weighted sum of the absolute logarithms and
using the product formula yields
\[
 \tfrac12\log q_j\le 2h(z)\le4h(\alpha)+2\log2 .
\]
In particular \(h(\alpha)>j\log2\). A bound \(B\ge1\)
for multiplicative height reduces the search to one
computable finite layer. In degree \(d\) the primitive
minimal polynomial has coefficients bounded by
\(2^dB^d\), by the formula for its Mahler measure.
Enumerate these polynomials up to the layer degree,
factor there and test the exact height using real
algebraic numbers. For a polynomial over \(F\), first
compute its roots as algebraic numbers in a finite
extension of its coefficient field. The coefficients
of all possible monic factors form a finite list of
algebraic numbers. Test each for membership in \(F\)
by the height procedure, using a rounded-up upper
bound. This gives the factorisation.
\end{proof}

We use compatible real embeddings to present the fields.
One may code an element by its first level and its
coordinates in a fixed rational basis there. Arithmetic,
equality, and the tests for the first level are effective.
For a set \(S\) of rational primes write
\[
 R_S(K)=\mathcal O_K[1/p:p\in S],\qquad
 R_S(F)=\bigcup_j R_S(K_j).
\]
Membership of an element of \(K_j\) in the latter ring
is equivalent to membership in \(R_S(K_j)\). A negative
valuation above a prime outside \(S\) remains negative
in every extension. For recursive \(S\) all these rings
are therefore computable, and existence of a root of a
univariate equation over any of them is decidable.

We impose one more local condition in constructing the
tower. At every \(j\ge2\) choose a fresh odd prime \(r_j\)
different from \(37,p_j,q_j\) and all previously processed
primes, splitting completely in the normal closure of
\(K_{j-1}\). Chebotarev gives such a prime, found by
search. Require ramification at exactly one place above
\(r_j\) and splitting at the others in \(K_j/K_{j-1}\).
In the initial weak approximation choose valuation one
at the former place and local squares at the others.
Include every place above \(r_j\) in the set for
Proposition~5.1(ii) of~\cite{MRT35}. This preserves these
conditions. The added ramification is at a good odd
place and is included in the parity calculation above.
If \(r_j\) appears later as a \(p_l\), ramification at
that step still makes all local degrees even, as required.

\begin{lemma}\label{lem:chain71}
Every finite subfield of this \(F\) equals one of the
\(K_j\).
\end{lemma}
\begin{proof}
The normal closure of each level has degree a power of
two. Indeed over the previous normal closure it suffices
to adjoin the square roots of the conjugate parameters.
Consequently any subfield \(M\subseteq K_j\) admits a
chain from \(\Q\) to \(M\) with quadratic steps. Apply
Galois correspondence to a maximal chain of subgroups
from the subgroup fixing \(M\) to the whole finite
two-group, where each maximal inclusion has index two.

Argue by induction on \(j\), starting with \(j=1\).
If \(M\) is not contained in \(K_{j-1}\), let \(N\)
be the first field in its chain outside \(K_{j-1}\).
Its predecessor is some \(K_i\) by induction. Thus
\(N/K_i\) is quadratic and \(NK_{j-1}=K_j\).

If \(i<j-1\), each place of \(K_i\) above \(r_j\)
has at least two extensions to \(K_{j-1}\), all with
completion \(\Q_{r_j}\). The base change of \(N/K_i\)
has the same local type at all extensions of that
place. This contradicts ramification at just one place.
Therefore \(i=j-1\) and \(M=K_j\). Every finite
subfield of the union lies in a finite level.
\end{proof}

\section[Deciding quadratics]{Quadratic equations over rings with prescribed denominators}
\label{sec:ray71}
A rational point on a quadratic hypersurface can have
unwanted denominators. We reserve very few primes to
change the point without introducing new denominators
outside the permitted set.

\begin{definition}\label{def:ray71}
Say that \(S\) meets every ray class if, for every number
field \(L\), finite modulus \(\mathfrak m\) and narrow
ray class of \(L\) modulo \(\mathfrak m\), infinitely many
prime ideals of degree one in that class lie over primes
in \(S\). The narrow condition includes positivity at
every real embedding for the generators in a ray
equivalence.
\end{definition}

\begin{lemma}\label{lem:ray71}
Suppose \(S\) meets every ray class. Let \(K\) be a
number field, \(B\) a finite set of finite places of \(K\)
and \(L\) a quadratic field or the split quadratic
algebra over \(K\), with involution \(\tau\).
Given \(u_v\in(L\otimes_K K_v)^\times\) for \(v\in B\),
one can approximate them arbitrarily closely by one
\(u\in L^\times\) which is a unit away from \(B\) and
the primes over \(S\). If all the prescribed values
have norm one, \(u\) can have norm one.
\end{lemma}
\begin{proof}
Work first without the norm condition, separately in
each field factor. Take an ordinary weak approximation
\(z\) to the specified values. Delete from \((z)\)
the prime powers at the places above \(B\), obtaining
a fractional ideal \(I\). For a modulus supported at all
the deleted or prescribed places with sufficiently high
exponents, choose a prime ideal \(\mathfrak q\) above
\(S\) in the class of \(I\), away from \(B\).
Write \(\mathfrak q I^{-1}=(b)\) with \(b\) congruent
to one modulo the modulus. The element \(zb\) has the
required properties since its ideal away from \(B\) is
\(\mathfrak q\).
For the norm condition first write each prescribed value
as \(z_v/\tau z_v\). Use \(z_v=1+u_v\) unless
\(u_v=-1\), when an invertible element of trace zero
works. Approximate the \(z_v\) and take the quotient.
\end{proof}

\begin{lemma}\label{lem:rotate71}
Let \(S,K,B\) be as above. Let \(q\) be a nonsingular
quadratic form in \(r\ge2\) variables over \(K\), and
let \(x_0\in K^r\) satisfy \(q(x_0)=c\ne0\).
Assume \(x_0\) integral outside \(B\) and \(S\).
On \(q=c\) one can approximate any prescribed points
at \(B\) by a \(K\)-point integral outside \(B\) and \(S\).
\end{lemma}
\begin{proof}
Write \((\, ,\,)\) for the polar form with
\((x,x)=q(x)\). At each \(v\in B\) perturb the target
\(y_v\) so that \(c^2-(x_0,y_v)^2\ne0\).
The excluded set is proper, since in coordinates along
\(x_0\) and its orthogonal complement the first
coordinate on the quadric is nonconstant. The smooth
geometrically integral quadric has Zariski dense
points in every nonempty local open subset, by local
parameters. Choose \(w\in K^r\) close to \(y_v-x_0\)
at all these places. The plane \(U=\langle x_0,w\rangle\)
is nondegenerate, and the second intersection
\[
             x_0-\frac{2(x_0,w)}{q(w)}w
\]
is close to \(y_v\) at each place. If \(B\) is empty
we may simply use \(x_0\).

In an orthogonal basis starting with \(x_0\), the form
on \(U\) is \(c(X^2-dY^2)\), \(d\ne0\).
Identify \(U\) with \(L=K[T]/(T^2-d)\). Multiplication
by an element of norm one sends \(x_0=1\) to the
corresponding point of the conic. Extend this linear
action by the identity on \(U^\perp\).
Only finitely many places outside \(B\) and \(S\)
need be added to make the basis change integral in
both directions, and \(1,T\) a basis of the maximal
order locally. At the added places prescribe the
identity, close enough to keep the image of \(x_0\)
integral. Lemma~\ref{lem:ray71} now gives the required
point. Indeed at all remaining places the multiplication
matrix of a unit preserves the lattice.
\end{proof}

\begin{theorem}\label{th:quad71}
If \(S\) is recursive and meets every ray
class, solubility of a single polynomial of total degree
at most two in any finite number of variables is decidable
over \(R_S(F)\) and over \(R_S(K)\) for every number
field \(K\). Coefficients belong to the respective rings.
\end{theorem}
\begin{proof}
First consider a number field. Affine linear systems
amount to an ideal or module membership test. Equivalently,
solve over the field, parameterise the affine solution space
and require integral points locally at the finitely many
noninverted places where the parametrisation has denominators.
These tests are linear algebra over a discrete valuation
ring. The parameters can approximate the local ones and be
integral elsewhere by the Chinese remainder theorem for
fractional ideals. We use this additive approximation below
as well.

Diagonalise the quadratic part and complete squares.
A nonzero linear term in the radical allows one coordinate
to be solved as a polynomial in the others. The same
additive approximation works, with finitely many local
integral tests at the bad places of the polynomial
parametrisation. Otherwise we have an invertible affine
change over the field and the equation
\[
                 q(x)=c,\qquad z\text{ free},
\]
where \(q\) is nonsingular of rank \(r\ge1\). Rank one
reduces to linear systems after testing a square. When
\(c=0\) and \(r=2\), use the two linear factors if the
form splits, and \(x=0\) otherwise. For \(c=0\) in
higher rank an anisotropic form also gives just \(x=0\).

For \(c\ne0\) and \(r\ge2\) test isotropy of
\(q\perp\langle-c\rangle\). This is equivalent to
representability, since an isotropic nonsingular \(q\)
contains a hyperbolic plane. For \(c=0,\ r\ge3\) test
isotropy of \(q\) itself. These field tests are effective
by Hasse--Minkowski~\cite{Quad51}. In the remaining
cases we have a field point, nonzero in the homogeneous
case, and can find one by enumeration.

Take \(B\) to contain the finite places of denominators
of this point, of the affine change and of its inverse.
At each noninverted place in \(B\) test integrality in
the \emph{original} variables. One procedure searches
for nonsingular integral solutions by Hensel lifting
and in parallel for an insoluble congruence modulo a
prime power. A unit derivative is unnecessary. It suffices
that the valuation of the error exceed twice that of a
nonzero partial derivative at an approximate point.
Compactness proves termination in the negative case.
When a singular point is possible, it lies on \(x=0\)
with \(c=0\). In the isotropic case adding sufficiently
small multiples of a nonzero isotropic vector produces
nonsingular local points, keeping the original coordinates
integral. All cases consisting only of linear spaces
were handled separately.

In case \(c\ne0\), Lemma~\ref{lem:rotate71} and additive
approximation in the free variables give the global
solution. At inverted places in \(B\) we may prescribe
the original field point. In case \(c=0\) choose a
hyperbolic plane so that \(q=X_1 X_2+q'(x')\).
On \(X_1\ne0\) solving for \(X_2\) gives weak
approximation, since the chart is dense locally around
every nonsingular point. First approximate all targets
at \(B\) by one field vector on the cone. Then multiply
that vector by a nonzero algebraic integer close to one
at \(B\) and divisible enough at all denominator primes
outside \(B\). This preserves the equation, keeps the
approximation and clears the extra denominators in the
\(x\)-coordinates. The free \(z\)-coordinates are chosen
separately. This proves sufficiency of the stated tests.

Now start over a finite coefficient layer \(K_j\) of \(F\).
Use Proposition~\ref{prop:tower71} for all square tests,
moving to a layer containing any factors found. Field
isotropy tests still needed have rank at least three.
For each such form take a layer beyond the stabilisation
of every bad rational prime other than 37, then one
further step. Good odd places remain isotropic by
nonsingular reduction. Real places persist and the
stabilised finite completions do not change. At 37
either the completions are unchanged or the last step
has even local degree. In the latter case every nonsingular
ternary subform from the preceding layer becomes isotropic.
Indeed the corresponding conic has quaternion class of
invariant zero or \(1/2\), killed by the quadratic local
extension~\cite{Voight}. Thus Hasse--Minkowski at this
finite layer gives the correct field answer over \(F\).
One may take as bad places all those over two and the
supports of the coefficients in a nonsingular diagonal
presentation.

In each remaining branch choose the field data and the
finite test set as above. Move up until every noninverted
place in this set away from 37 has stabilised. For
linear systems integral solubility is unchanged by
extension of local fields by Smith normal form. For
the other branches only the case of a noninverted,
inert 37 needs an additional argument.

At a place above 37 diagonalise the original integral
quadratic part by an integral invertible transformation.
Two is a unit, so a vector with value of smallest
coefficient valuation is obtained from a basis vector
or a sum of two, and splitting it off uses integral
operations. If \(v(b)<v(a)\), the image of \(aX^2+bX\)
on the integers is exactly \(b\mathcal O\), by Hensel's
lemma after division by \(b\). This includes \(a=0\)
with \(b\ne0\). Otherwise an integral translation
completes the square when \(a\ne0\).
Thus we test a sum
\[
        c_0+\sum_i \pi^{e_i}u_iX_i^2
           +\sum_j\pi^{f_j}Y_j=0
\]
with unit \(u_i\) and uniformiser \(\pi\).
Pass up one unramified quadratic step, which makes all
old units squares. If \(c_0=0\) there is a solution.
Otherwise write \(h=v(c_0)\). A linear term of order
at most \(h\) suffices, as does \(e_i\le h\) of the
same parity as \(h\). Two exponents \(e_i\le e_l\le h\)
of the same parity suffice as well. Scale the first
variable by \(\pi^{(e_l-e_i)/2}\), then use the split
sum of two squares. In the remaining case at most one
term can contribute modulo \(\pi^{h+1}\), and its
valuation has the wrong parity. This obstruction
persists up the unramified tower.

Local failure now persists in every higher layer, and
local success gives a solution in the present layer
by the number field argument. This proves the decision
assertion.
\end{proof}

\section[Selecting multiples]{Selecting multiples with controlled denominators}
\label{sec:sel71}

The two coefficient choices serve different purposes.
The cubic counts individual points by specifying a
valuation. The quartic uses an interval at the real
place. In both cases the allowed denominators select
which multiples of \(P\) can occur.

\subsection{The orders needed for the selection}
The model of \(E\) is minimal of discriminant \(37\), and
\(E(\Q)=\Z P\) with \(P\) of infinite order~\cite{LMFDB}.
Denote the identity of the projective curve by \(O\).
For a good prime \(q\) put \(t_q=\operatorname{ord}_{E(\F_q)}(P)\).
At such a prime the coordinates of \([n]P\), \(n\ne0\), are both
\(q\)-integral exactly when \(t_q\nmid n\). Indeed reduction lies
outside the affine chart precisely when it equals \(O\). The same
criterion holds at \(37\) with the order taken in the group of smooth
points of the reduction. The partial derivative with respect to \(y\)
at \(P\) is one, so \(P\) and its multiples specialise in that group.
The smooth group has at most \(2\cdot37+1\) points, and the
order of \(P\) in it is greater than one. Write \(t_{37}\) for that order.

We first treat the orders above \(100\).
The general primitive divisor theorem of Silverman~\cite[Lemma 9]{Silverman88}
allows finitely many exceptions. For this curve Everest, McLaren and
Ward~\cite[Example 2.7]{EMW} give the stronger odd-index bound of three.
To make explicit both the cutoff we need and the treatment of the bad
prime, we include a proof for the indicated range.

\begin{lemma}\label{lem:orders71}
Every odd integer \(n>100\) occurs as \(t_q\) for a good prime \(q>5\).
Every sufficiently large integer, of either parity, occurs as such an order.
For any good prime \(p\ge3\), the order of \(P\) modulo \(p^k\), for
\(k\ge1\), is \(t_p p^{b(k)}\). The nondecreasing sequence \(b(k)\)
starts at zero, has increments at most one and takes every nonnegative
integer value. The corresponding moduli can be found by search.
\end{lemma}
\begin{proof}
For a nonzero multiple \(R\) of \(P\) write \(x(R)=a/b\) in reduced
form with \(b>0\), and put \(h(R)=\log\max(|a|,b)\).
The duplication formula is
\[
 x([2]R)=\frac{f(x(R))}{g(x(R))},\qquad
 f(X)=X^4+2X^2-2X+1,\quad g(X)=4X^3-4X+1 .
\]
Put \(M=\max(|a|,b)\). After homogenisation to degree four both
values are bounded by \(9M^4\) in absolute value. The numerator is
at least \(a^4+b^4/2\), by completing the square. It is coprime to
\(b\), so the common divisor of the two values divides
\(|\operatorname{Res}(f,g)|=37^2\) by the resultant identity.
For the last computation use \(f=(g'/4)^2-2Xg\) and
\(\operatorname{disc}(g)=16\cdot37\).
It follows that
\[
 |h([2]R)-4h(R)|\le\log(2\cdot37^2)<9 .
\]
The limit \(\mathcal H(R)=\lim_{k\to\infty}4^{-k}h([2^k]R)\)
therefore differs from \(h(R)\) by at most three.
This is the quadratic canonical height with the normalisation given
by the full logarithmic \(x\)-height~\cite[Chapter VIII]{AEC}.
In particular \(\mathcal H([n]P)=n^2\eta\), where
\(\eta=\mathcal H(P)\). From
\(x([16]P)=480106/4225\) by duplication we get
\(\eta\ge(\log480106-3)/256>1/30\).

Let \(d_n\) be the full denominator of \(x([n]P)\), \(n>0\).
The three real zeros of \(g\) lie respectively in
\((-2,-1),(0,1/2),(1/2,1)\).
Since \((2y+1)^2=g(x)\), the point \(P\) lies on the compact oval,
which is the nonidentity component of \(E(\mathbb R)\).
Thus every odd multiple has \(|x|\le2\). For odd \(n\) this gives
\[
 \eta n^2-3-\log 2\le\log d_n\le\eta n^2+3.
\]

Suppose \(n>100\) is odd and no prime has order \(n\).
For each \(q\mid d_n\) choose a prime \(r\mid n/t_q\).
The points \([n/r]P\) and \([n]P\) both reduce to \(O\).
The local parameter \(-x/y\) has valuation half the denominator
exponent there. For \(q\ge3\) the formal logarithm on the kernel of
reduction preserves positive valuations~\cite[Chapter IV]{AEC}.
For \(q=2\) the multiplier \(r\) is odd, so its linear term alone
determines the valuation. Thus
\(\nu_q(d_n)=\nu_q(d_{n/r})+2\nu_q(r)\) in both cases,
as in the denominator argument of~\cite[\S3]{Poonen03}. It follows that
\[
 d_n\ \bigm|\ n^2\prod_{r\mid n,\ r\ {\rm prime}}d_{n/r}.
\]
Take logarithms. Since \(\sum_{k\ge3}k^{-2}<1/2\) and \(n\) has at
most \(\log n/\log3\) distinct prime factors, we would have
\[
 n^2/60<\eta n^2/2\le 3+\log 2+(2+3/\log3)\log n
       <4+5\log n .
\]
This fails at \(100\) and the difference between the left and right
bounds increases thereafter. The resulting order \(n\) cannot occur
at \(37\) or any prime at most five, by the group sizes.
For general sufficiently large \(n\) the assertion follows directly
from~\cite[Lemma 9]{Silverman88}. A prime occurring in \(d_n\) for the
first time has order \(n\), and each of the excluded primes has a fixed
order. No numerical cutoff for even indices will be needed.

Finally the kernel of reduction from level \(p^{k+1}\) to level \(p^k\)
is killed by \(p\), as is seen by adding the local parameters modulo
\(p^{k+1}\). Thus successive orders stay fixed or increase by a factor
\(p\). A bounded sequence would make a fixed positive multiple of \(P\)
equal to \(O\) at every level and hence over \(\Q_p\), contrary to
infinite order. All the finite orders can be computed in the finite
groups, which proves the search assertion.
\end{proof}

\subsection{Two families of congruences}
Modulo three the right hand side of the equation of \(E\) vanishes for
each \(x\). There are six affine points and \(O\), so \(t_3=7\).
Also \(t_5=8\), since \([4]P=(2,-3)\) reduces to a nonzero
point of order two at five.  We record a small extension of Lemma~\ref{lem:orders71}.
For every odd \(n\ge7\) there is a prime \(q\) with
\(t_q=n\). We include orders at two and three and use the
smooth group at 37. Above 100 this is the lemma. Here
is a finite verification for the remaining orders, using
only operations on rational numbers and integers. For
\([n]P=(x_n,y_n)\) let \(D_n\) be the positive reduced
denominator of \(x_n\).
\begin{quote}\small
Start with \((x_1,y_1)=(0,0)\), \((x_2,y_2)=(1,0)\).
For \(2\le j<99\) set \(a=y_j/x_j\),
\(x_{j+1}=a^2-x_j\), \(y_{j+1}=-1-a x_{j+1}\).
For odd \(n=7,9,\ldots,99\) set \(d=D_n\) and
\(h=\prod_{r\mid n,\ r\ {\rm prime}}D_{n/r}\).
While \(\gcd(d,h)>1\) replace \(d\) by \(d/\gcd(d,h)\).
Count one success if \(d>1\).
\end{quote}
The counts on \(7\)--\(29\), \(31\)--\(59\),
\(61\)--\(99\) are \(12,15,20\), respectively.
Indeed the recurrence is addition of \(P\), and
\(x_j\ne0\) for \(j\ge2\) by infinite order. A remaining
prime has order dividing \(n\) but no \(n/r\), hence
order \(n\).

For use at prime powers, \(t_2=5\) by direct enumeration
and \(t_{37}=38\). In the same recurrence \(37\mid D_{38}\)
and the denominators at \(1,2,19\) are units modulo 37.
This proves the assertion in the smooth group.

\begin{lemma}\label{lem:label71}
For an affine point \([n]P\) with coordinates in
\(R_S(\Q)\), \(3,5\notin S\), the equations
\(x=b(4+15X)\), \(y=9+15Y\) are soluble in that ring
precisely for
\[
 n\equiv3\pmod8,\qquad n=1+7k,\qquad
              k\equiv3^{4\nu+3}\pmod {3^{4\nu+4}} .
\]
\end{lemma}
\begin{proof}
At five the point must reduce to
\((-1,-1)=[3]P\), since \(b\equiv1\pmod5\). At
three it reduces to \(P\), so \(n=1+7k\).
The case \(k=0\) fails at five. Now
\[
      [7]P=(-5/9,8/27),\qquad t([7]P)=15/8,\quad t=-x/y.
\]
For \(h=v_3(k)\) the formal parameter of \([7k]P\)
is congruent to \(k(15/8)\) modulo \(3^{h+2}\).
Indeed the formal logarithm at \(t\in3\Z_3\)
equals \(t\) modulo \(3^{v_3(t)+1}\), by integrating
the integral invariant differential term by term.
It preserves valuation and converts multiplication
to ordinary multiplication. Translating a point \(R\)
of this kernel by \(P\) gives
\[
       x(P+R)=t^{-2}-x(R)=(t^{-1}-1)/x(R)
                       =t+O(t^2)
\]
with integral coefficients, by the equation of \(E\).
Consequently \(v_3(x)=h+1\) and
\(x/3^{h+1}\equiv k/3^h\pmod3\). This proves the
claimed condition at three, where \(x/b\equiv1\pmod3\)
is required. Away from these two primes the inverse
change has integral coefficients.
\end{proof}

\subsection{Two lists of primes}
For every new distinct output counted by \(D_{i,e}\) request
one prime \(\ell>100\) satisfying Lemma~\ref{lem:label71}.
This is a reduced progression by the Chinese remainder
theorem. For each pair with \(e\in W_i\), request
infinitely many primes \(\ell>100\) with
\begin{align}
 &\ell\equiv1\pmod{40},\qquad
 \ell\equiv1\pmod{t_p p^{h-1}}\quad(p^h\parallel a),
 \label{eq:ordersel71}\\
 &x_\ell>0,\qquad 2y_\ell+1>0,\qquad
                |1/x_\ell-m|<1/(2a). \label{eq:interval71}
\end{align}
Here \((x_n,y_n)=[n]P\) for \(n\ne0\).
These congruences preserve \(P\) modulo every \(p^h\)
indicated, including at 37 by the same smooth kernel
filtration. They also preserve \(P\) modulo eight by
\(t_2=5\). Each fixed request has a positive proportion
of primes. For the real conditions use the arc through
\(x=1/m\) on the upper part of the compact oval, where
\(2y+1>0\). In the circle coordinate translated by
\(P\), the multiples have angles
\((\ell-1)\theta/2\), where \(\theta\) is the irrational
angle of \([2]P\). Apply Vinogradov's prime
equidistribution theorem as in~\cite[Lemma 6.1]{Poonen03}.
Expanding a progression indicator as a finite sum of
additive characters shifts nonzero frequencies by
rationals, leaving them irrational.

At stage \(s\ge1\) we can additionally require \(\ell>2^s\)
and
\[
       \sum_{p\mid d_\ell}p^{-2/3}<2^{-s}.
\]
Indeed for primes \(\ell>5\) the sets of prime factors of
\(d_\ell\) are disjoint, by the order test. For their union
\(B_H\) over \(5<\ell\le H\) the height bound in
Lemma~\ref{lem:orders71} gives
\(\sum_{p\in B_H}\log p\ll H^2\pi(H)\ll H^3/\log H\).
Set \(B=H^3/\log H\). By partial summation over primes up
to \(B\) and the last bound above \(B\),
\[
 \sum_{p\in B_H}p^{-2/3}
 \ll \frac{B^{1/3}}{\log B}
       +\frac{B^{-2/3}}{\log B}\frac{H^3}{\log H}
 \ll\frac H{(\log H)^{4/3}}=o(\pi(H)).
\]
This proves termination of a search by strict inequalities,
using rational arithmetic and real algebraic numbers.

Dovetail the requests, serving at most one per stage
in order of arrival. For repeated requests issue a new
one after each service. Always take \(\ell\) strictly
larger than all indices already chosen. The union
\(\Lambda\) of the lists and the data attached to its
members are recursive, since after \(s\) stages all
future choices exceed \(2^s\).

\begin{proposition}\label{prop:select71}
There are disjoint recursive sets \(T^+,T^-\) of natural
density zero among primes with
\(\sum_{p\in T^+}p^{-2/3}<\infty\), such that every
\(S\supseteq T^+\) disjoint from \(T^-\) meets every
ray class, contains 37 and omits three and five. For
every odd \(|n|\ge7\),
\[
 [n]P\text{ has both coordinates in }R_S(\Q)
            \quad\Longleftrightarrow\quad |n|\in\Lambda.
\]
One may choose such \(S\) recursive of any prescribed
computable relative density in \([0,1]\) simultaneously
in every reduced arithmetic progression.
\end{proposition}
\begin{proof}
Begin \(T^+\) with 37 and every prime of order
\(\ell\in\Lambda\). Begin \(T^-\) with three and five.
For each odd prime \(l\ge7\) outside \(\Lambda\) put
the least prime of order \(l\) in \(T^-\). Do the
same for every order \(l l'\), allowing repetitions,
with \(l,l'\in\Lambda\cup\{3,5\}\).
The verification for small orders and Lemma~\ref{lem:orders71}
give existence, and \(t_{37}=38\) prevents a conflict.
The sets so far are recursive by computing the order
of the proposed prime and testing smaller primes if
necessary. A composite odd index either has an unselected
prime factor at least seven, or is divisible by one of
the listed products. This proves the equivalence, which
persists under any further enlargement of \(T^+\)
avoiding \(T^-\).

The selected denominators have the required summability
by construction. For \(T^-\), the products account for
\(O((1+\log X)^2)\) primes up to \(X\), since
\(t_p\le 2p+1\) and the selected indices grow at least
geometrically in the stage number. For the prime orders
use Poonen's argument~\cite[Lemma 9.3 and Proposition 9.4]{Poonen03}.
Our curve has nonintegral \(j=48^3/37\), hence no complex
multiplication. For fixed \(t\) the primes for which the
group size has fewer than \(t\) distinct prime factors
have density zero. For each remaining prime \(p\le X\)
chosen for a prime order \(l\) we have
\(2^{t-1}l\le 2X+1\). At most one prime was chosen per
\(l\). Dividing by \(\pi(X)\) and then letting \(t\)
increase proves the density assertion.

Enumerate, with repetitions, number fields, finite
moduli and fractional ideals coprime to them. For the
\(s\)-th entry choose a rational prime \(p>2^{3s}\)
larger than all previous choices in this enumeration,
outside \(T^-\), supporting a degree-one prime ideal
in the indicated narrow ray class. Add \(p\) to \(T^+\).
Indeed the prime ideal theorem in ray classes gives a
positive proportion of the prime ideals, and those of
degree greater than one have density zero by norm.
The bounded number over each rational prime allows the
exclusion of \(T^-\)~\cite{MilneCFT,Cheb51}. The search
can enumerate witnesses for the ray equivalence. This
last sequence is recursive by its growth and preserves
summability.

For a prescribed computable density \(\delta\), at the
\(j\)-th prime \(p\) use a rational approximation
\(\delta_j\) within \(1/j\) of \(\delta\). Include
\(p\) if \(\{p\sqrt2\}<\delta_j\), overriding the rule
on \(T^+\cup T^-\) as prescribed. Prime equidistribution
in each reduced progression and squeezing between
fixed thresholds \(\delta\pm\epsilon\) prove the claim.
\end{proof}

\section[Three variables in the union]{A quartic surface and its finite layers}
\label{sec:sur71}
Use the notation of Definition~\ref{def:sur71}.
The real place recovers the program and its input.
Local conditions on a sum of two squares will force
solutions to move up the tower.

\begin{lemma}\label{lem:geom71}
For \(r=2,3\) every \(V_{r,i,e}\) is smooth and
geometrically integral of degree four. Every real
solution satisfies \(0<x<1/8\) and \(|1/x-m|<1\).
Conversely, if \(x>0\) and \(|1/x-m|<1/(2a)\),
then \(g(x)>0\) and \(\sqrt{g(x)}>B(x)>0\).
\end{lemma}
\begin{proof}
Replace \(a\) by three to bound \(B\) from below.
The resulting quadratic has positive leading coefficient
and discriminant \(52+24m-12m^2<0\). If \(|x|\ge1/8\)
and \(g(x)\ge0\), then
\[
 B(x)\ge 1-2x+189x^2>
 1+2|x|+2|x|^{3/2}\ge\sqrt{g(x)} .
\]
Here \(|m-1/x|\ge8\) and
\(189|x|>4+2\sqrt{|x|}\). In the smaller interval
\(H>7/10,\ g\ge1/2\), and
\[
 \sqrt{g(x)}-H(x)=
 \frac{(2-8x-9x^2)x^2}{\sqrt{g(x)}+H(x)} .
\]
At zero \(B(0)>1\). At negative \(x\) the right
side is less than \(3x^2\), whereas
\(a(mx-1)^2\ge 3m^2x^2\). At positive \(x\) it is
less than \(2x^2\), so \(B\le\sqrt g\) forces
\(|m-1/x|<1\). Under the narrower condition in the
converse, \(0<x<7/100\). The numerator coefficient
exceeds one and the denominator is at most two.
Now \(a(mx-1)^2<x^2/(4a)\).

On \([0,1/8]\) we have \((\sqrt g)''\le3/\sqrt2\)
and \(B''\ge1530\). Thus \(\sqrt g-B\) is strictly
concave, negative at the endpoints and positive at
\(1/m\). Its two zeros there are simple. These account
for all the real zeros of \(B^2-g\), so the remaining
two are a distinct nonreal conjugate pair. At a singular
point put \(s=B+\sum U_j^2\). If \(s=0\), then
\(g=g'=0\), impossible. Otherwise all \(U_j\) vanish
and \(B^2-g\) has a multiple zero, again impossible.
To prove geometric integrality first adjoin \(s\) with
\(s^2=g(x)\). This gives an integral curve over
\(\overline\Q\), since \(g\) has simple roots. Over its
function field the quadric \(\sum U_j^2=s-B\) has
homogenised rank \(r+1\ge3\). It is geometrically
integral. Monicity in \(U_r\) embeds the coordinate
ring in its localisation over that function field.
Eliminate \(s\) to finish the proof.
\end{proof}

\begin{lemma}\label{lem:lift71}
Suppose \(S\) meets every ray class. Let \(d\) be a
positive rational number in \(R_S(\Q)\), integral at
two and congruent to five modulo eight. The quadric
\(\sum_{j=1}^r U_j^2=d\) has Zariski dense points over
\(R_S(\Q)\) for \(r=3\), and over \(R_S(F)\) for \(r=2\).
\end{lemma}
\begin{proof}
For three squares clear the denominator by the square
of an odd integer supported on \(S\). The resulting
positive integer is still five modulo eight, so the
three-square theorem applies.

For two squares take a level \(K_j\) at which all odd
primes \(p\equiv3\bmod4\) with \(v_p(d)\ne0\) have
even local degrees. At an odd place where \(-1\)
is a square the form splits and represents integral
values integrally. Otherwise the residue field has
cardinality three modulo four. For \(p\equiv3\bmod4\)
this means the residue degree is odd. At places in
the indicated support the ramification index is then
even, so the valuation of \(d\) is even. Every unit
is a sum of two squares by the residue field norm
and Hensel lifting. Scaling by a uniformiser power
gives the required representation, integral whenever
\(d\) is integral. At two use \(d=4+(d-4)\), since
\(d-4\equiv1\pmod8\). Positivity handles every real
place. Apply Hasse--Minkowski and
Lemma~\ref{lem:rotate71} with targets at the
noninverted denominator places of a field point.

In either case take a prime \(p\in S\) split in
\(\Q(\sqrt{-1})\), available by Definition~\ref{def:ray71}.
Write \(p=\pi\bar\pi\) in the Gaussian integers.
The powers of \(\pi/\bar\pi\) give infinitely many
distinct rotations of any nonzero coordinate pair,
with coefficients in \(\Z[1/p]\). This proves density
on the conic. On the sphere first rotate a nonzero
pair to get infinitely many values of one coordinate,
then rotate the remaining pair for each value except
the at most two where both remaining coordinates
vanish. These circles are dense in the sphere in the
Zariski topology.
\end{proof}

\begin{theorem}\label{th:frontier71}
There is a computable infinite totally real field \(F\)
with effective bounded-height enumeration and factorisation,
and there are disjoint recursive sets \(T^+,T^-\) of
density zero among primes, with
\(\sum_{p\in T^+}p^{-2/3}<\infty\), having the following
properties. For each recursive \(S\) containing \(T^+\)
and avoiding \(T^-\), put \(R_0=\Z[S^{-1}]\) and
\(R=\mathcal O_F[S^{-1}]\).
\begin{enumerate}
\item Over each ring one can decide every univariate
equation and every single quadratic equation in any
number of variables. Yet the smooth cubics of
Definition~\ref{def:sur71} satisfy
\[
            \# C_{i,e}(R_0)=\# C_{i,e}(R)=\# D_{i,e}.
\]
\item The smooth geometrically integral quartics satisfy
\[
 e\in W_i \quad\Longleftrightarrow\quad
 V_{2,i,e}(R)\ne\varnothing
 \quad\Longleftrightarrow\quad
 V_{3,i,e}(R_0)\ne\varnothing .
\]
Each nonempty point set in this equivalence is Zariski
dense. For every \(i,e\) the two varieties have Zariski
dense points over \(F,\Q\), respectively, integral at
all places over any prescribed finite list of rational
primes.
\item Always \(V_{2,i,e}(R_0)=\varnothing\). For every
number field \(K\subset F\) there is \(\epsilon_K>0\)
such that, uniformly in \(i,S\), for \(X\ge3\)
\[
 \#\{0\le e\le X:V_{2,i,e}(\mathcal O_K[S^{-1}])
                       \ne\varnothing\}
             \ll_K X(\log X)^{-\epsilon_K}.
\]
\end{enumerate}
The same \(S\) can realise any one prescribed computable
density in \([0,1]\) in every reduced arithmetic progression.
\end{theorem}

\begin{proof}
Use Propositions~\ref{prop:tower71} and~\ref{prop:select71}.
The algorithms were proved there and in
Theorem~\ref{th:quad71}. On the cubic, the change
of coordinates is invertible over \(\Q\).
Because \(E(F)=E(\Q)\), every point over \(R\)
already lies over \(R_0\). The congruences of
Lemma~\ref{lem:label71} exclude \(|n|=1,3,5\).
By Proposition~\ref{prop:select71}, \(|n|\) belongs
to one of the two lists. Of the signed classes
\(\pm1,\pm3\bmod8\), only the positive sign on
the cubic list gives three. The valuation at three
then recovers \(\nu\), and hence the pair \(i,e\).
Each distinct output gives exactly one index and
exactly one point. This proves (i).

For a quartic point over either ring set
\(s=B+\sum U_j^2\). The pair
\((x,y)=(x,(s-1)/2)\) lies on \(E(F)\). Thus both
coordinates are rational and \(x\in R_0\).
The monic equation for \(y\) gives \(y\in R_0\),
even when two is not inverted. At five the abscissa
vanishes, so the reduction is \(P\) or \(-P\).
Hence \(n\equiv\pm1\pmod8\), with \(n=\pm1\)
excluded by \(x>0\) in Lemma~\ref{lem:geom71}.
The order test leaves only the second list.
Its condition~\eqref{eq:interval71} and
\(|1/x-m|<1\) identify the same centre, since
different centres differ by at least four.
The sign is positive on this list since \(s>0\).
This proves necessity and identifies the exact
multiple even if its two square coordinates lie
in a larger field.

Conversely, for a selected prime of the second list
for this pair take \(X=x_\ell/5\in R_0\) and
\[
              d=2y_\ell+1-B(x_\ell)\in R_0 .
\]
Lemma~\ref{lem:geom71} gives \(d>0\). Modulo eight
the multiple equals \(P\), so \(d\equiv-a\equiv5\).
Lemma~\ref{lem:lift71} gives dense sets in the
corresponding fibres. Infinitely many distinct
multiples occur, hence the union is Zariski dense.
Indeed a proper closed subset of an integral
\(r\)-dimensional variety can contain only finitely
many distinct irreducible fibres of dimension \(r-1\).
To impose only finitely many integrality conditions,
take infinitely many primes satisfying
\eqref{eq:ordersel71}--\eqref{eq:interval71} regardless
of the enumeration. Add the conditions
\(\ell\equiv1\bmod t_p\) at the prescribed primes.
Use Lemma~\ref{lem:lift71} for the cofinite set
inverting all other primes. This proves (ii).

Finally, if \(p^h\parallel a\), then
\(x_\ell,y_\ell\equiv0\bmod p^h\) by the selection.
The identity \(y+x=x^3-y^2\) gives
\[
 d=2(y+x)+3x^2-a(mx-1)^2,\qquad v_p(d)=h .
\]
As \(a\equiv3\bmod4\), some prime \(p\equiv3\bmod4\)
has odd exponent. A sum of two rational squares
has even valuation there, proving the first assertion
of (iii). The same obstruction applies in \(K\) if
there is an unramified degree-one place at \(p\).

Take the normal closure \(L\) of \(K(\sqrt{-1})\)
over \(\Q\). The normal closure of \(K\) is totally
real. By Chebotarev~\cite{Cheb51} the primes with
Frobenius complex conjugation have density
\(\delta=1/[L:\Q]\), since conjugation is central.
They split completely in \(K\) and are three modulo
four. For each such \(p\) we must avoid the \(p-1\)
classes modulo \(p^2\) on which \(v_p(8e+3)=1\).

For completeness, restrict to these primes up to
\(z=X^{1/(10k)}\), with \(k=\lceil20\log\log X\rceil\)
for large \(X\). Write \(u_p=(p-1)/p^2\).
Upper inclusion--exclusion through \(2k\) primes has
total counting error
\(O(\sum_{d\le z^{2k}}d)=O(X^{2/5})\), since a product
\(d\) of distinct primes contributes at most \(d\)
classes modulo \(d^2\). Divided by \(X\), the main sum
is at most
\[
       \prod_{p\le z}(1-u_p)
       +\frac{(\sum_{p\le z}u_p)^{2k+1}}{(2k+1)!},
\]
where both expressions use just the chosen primes.
This follows by the next lower inclusion--exclusion
bound for independent events. By partial summation
\(\sum u_p=(\delta+o(1))\log\log z\).
The factorial term is \(O((\log X)^{-2})\) by
\(j!\ge(j/\mathrm e)^j\). The product is at most
\((\log X)^{-\delta+o(1)}\). Any fixed
\(0<\epsilon_K<\delta\) suffices. This proves (iii).
\end{proof}

\begin{example}\label{ex:one71}
For \(i=e=0\) the cubic requires \(b=81\).
The prime \(6427=1+7\cdot27\cdot34\) is three modulo
eight, and \(34\equiv1\bmod3\). Thus it passes the
two congruences of Lemma~\ref{lem:label71}. This
checks the label and makes no assertion about when
a program prints an output. For the surface the
parameters are \(m=16,\ a=3\), and at \(x=1/16\)
\[
 B=221/256,\quad g=769/1024,\quad g-B^2=375/65536 .
\]
The real fibre is nonempty. The prime \(281\) satisfies
the finite conditions \(\ell\equiv1\bmod40\) and
\(\ell\equiv1\bmod7\). At this multiple \(d\equiv5\bmod8\)
and \(d\equiv6\bmod9\), illustrating the difference
between the dyadic condition and the obstruction at
three. These two prime examples test separate parts
of the construction. Neither is asserted to be a
selected index.
\end{example}

\begin{corollary}\label{cor:degree71}
For any computably enumerable \(A\subseteq\mathbb N\)
and total computable \(f\colon\mathbb N\to\mathbb N\)
there are a fixed \(i\) and a strictly increasing
computable sequence \(e_n\) such that
\(V_{2,i,e_n}(R)\ne\varnothing\) exactly for \(n\in A\).
Every such solution has
\[
              [\Q(X,U_1,U_2):\Q]>f(n).
\]
In fact each nonzero rational linear form in \(U_1,U_2\)
takes a value of degree greater than \(\max(f(n),2^n)\).
For this family, on each fixed finite layer only
finitely many inputs are soluble, with an effective
bound on their indices. All conclusions hold at once
for the rings in Theorem~\ref{th:frontier71}.
\end{corollary}
\begin{proof}
Choose \(j\ge n\) with \(2^j\ge f(n)\). Find a
prime \(p\equiv3\bmod4\) splitting completely in \(K_{j+1}\),
as in part (iii) of the theorem. Take \(e_n\) above
the preceding term with \(8e_n+3\equiv p\bmod p^2\).
This search makes no use of membership in \(A\).
Choose \(i\) with \(W_i=\{e_n:n\in A\}\).
By the valuation calculation in the proof of the theorem
no solution occurs over \(R_S(K_{j+1})\). Suppose that
a nonzero rational linear form in the last two coordinates
took a value of degree at most \(2^j\). The value then
belongs to \(K_j\) by Lemma~\ref{lem:chain71}. The
abscissa and the sum of the two squares are rational
by the elliptic point calculation. Intersecting this
circle with the line over \(K_j\) puts both coordinates
in an extension of degree at most two over \(K_j\).
The quadratic coefficient after substitution is nonzero
since the form has rational coefficients. By the chain
lemma the coordinates lie in \(K_{j+1}\), hence in
\(R_S(K_{j+1})\) by persistence of negative valuations.
This contradiction proves the stronger assertion.
In particular
on layer \(K_h\) one need only consider \(n<h\).
\end{proof}

The last corollary uses a computable change of the
input. The polynomial dependence in the main theorem
is on \(i,e\), before this change. There is no claim
of a single sequence exceeding all computable functions.
Also, no quartic here has an ordinary integral point,
since \(x=5X\) must belong to \((0,1/8)\).

\begin{corollary}\label{cor:finitely71}
Let \(B_0\) be any finite set of rational primes.
Over \(\mathcal O_F[B_0^{-1}]\), or over any of its
subrings, both quartic families together admit points
for at most \(\#(B_0\setminus\{2,3,5,37\})\) pairs \((i,e)\). An effective
finite list of this size depending only on \(B_0\)
contains every such pair.
\end{corollary}
\begin{proof}
The recovered elliptic point is rational and integral
away from \(B_0\) by the same monic equation for \(y\).
Since \(0<x<1/8\), the point is on the compact oval
and hence its index is odd. The abscissae at \(1,3,5,7\) are
\(0,-1,1/4,-5/9\), respectively, and negating
an index preserves the abscissa. For every remaining
odd \(|n|\ge9\), Lemma~\ref{lem:orders71} and the
verification up to 99 give a prime of order \(|n|\).
This prime belongs to \(B_0\), and the four displayed
primes have orders \(5,7,8,38\), respectively, so none
can serve. Distinct absolute indices require distinct
primes. Compute the possible orders and the corresponding
abscissae. For each, \(|1/x-m|<1\) leaves at most
one possible centre and thus at most one pair.
\end{proof}
In particular this applies to every finitely generated
subring of \(F\), by taking all denominator primes
of a generating set. It also applies when \(B_0\)
contains primes excluded in Proposition~\ref{prop:select71}.

\begin{corollary}\label{cor:orders71}
Let \(N\ge1\) have no prime factor three modulo four.
The cubic count and the ternary quartic equivalence,
including density on affirmative inputs, hold over
every ring \(R_0+NR\subseteq D\subseteq R\).
For \(N=5\) there are proper examples of finite
additive index.
\end{corollary}
\begin{proof}
The cubic count follows from rationality. For a selected
quartic index, \(d\) is integral at the noninverted primes
dividing \(N\). At each such odd prime a split sum of
two squares represents it integrally over \(\Z_p\).
At two use \(4+(d-4)\) as before. Prescribe this same
pair at every place of the chosen layer over \(p\).
Approximate it modulo \(p^{v_p(N)}\) by a common
pair of ordinary integers for all these primes, using
the Chinese remainder theorem. In Lemma~\ref{lem:rotate71}
include these places with the given local targets and
the same precision. The resulting two coordinates are
in \(R_0+NR\), and rotations with coefficients in
\(R_0\) preserve this condition. Density follows as before.

After the stabilisation at five, choose two different
places over one place of the stabilised layer, and
continue them up the tower. They give two residue maps
from \(R\) to the same finite residue field, agreeing on
\(R_0\). The subring where the maps agree contains
\(R_0+5R\). The difference of the maps is surjective
as an additive map by the Chinese remainder theorem
at the first level where the places differ. Its kernel
is therefore proper and of finite additive index.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{Poonen03} B. Poonen.
\href{https://arxiv.org/abs/math/0306277}{Hilbert's Tenth Problem and
Mazur's conjecture for large subrings of \(\Q\)}.
\emph{J. Amer. Math. Soc.} \textbf{16} (2003), 981--990.
\bibitem{EES} K. Eisentr\"ager, G. Everest and A. Shlapentokh.
\href{https://arxiv.org/abs/1012.4878}{Hilbert's Tenth Problem and
Mazur's conjectures in complementary subrings of number fields}.
arXiv:1012.4878v2, 2011.
\bibitem{MRT35} B. Mazur and K. Rubin.
\href{https://arxiv.org/abs/0904.3709}{Ranks of twists of elliptic curves and Hilbert's tenth problem}.
\emph{Invent. Math.} \textbf{181} (2010), 541--575.
\bibitem{Wid51} M. Widmer.
\href{https://arxiv.org/abs/1205.2491}{On certain infinite extensions of the rationals with Northcott property}.
See Proposition 1 and (5), a relative discriminant estimate from
J. H. Silverman, \href{https://doi.org/10.1215/S0012-7094-84-05118-4}{Lower bounds for height functions}, Theorem 2.
\bibitem{LMFDB} The LMFDB Collaboration.
\href{https://www.lmfdb.org/EllipticCurve/Q/37/a/1}{Elliptic curve
\(37.\mathrm{a}1\) over \(\Q\)}. Mordell--Weil group and generators.
\bibitem{CFOSS35} J. E. Cremona, T. A. Fisher, C. O'Neil, D. Simon and M. Stoll.
\href{https://johncremona.github.io/papers/mcom2858.pdf}{Explicit \(n\)-descent on elliptic curves III. Algorithms}.
\emph{Math. Comp.} \textbf{84} (2015), 895--922.
\bibitem{AEC} J. H. Silverman.
\href{https://doi.org/10.1007/978-0-387-09494-6}{The Arithmetic of Elliptic Curves}.
Second edition, Springer, 2009.
\bibitem{Quad51} P. Koprowski and A. Czoga{\l}a.
\href{https://arxiv.org/abs/1304.0708}{Computing with quadratic forms over number fields}.
See Algorithms 2--5 on local and global isotropy.
\bibitem{Voight} J. Voight.
\href{https://doi.org/10.1007/978-3-030-56694-4}{Quaternion Algebras}.
Springer, 2021. See Chapter 14 on ramification and embeddings and
Chapter 28 on strong approximation and the type set.
See also \href{https://doi.org/10.1007/978-3-030-56694-4_39}{Chapter 39} on the volume formula.
\bibitem{Silverman88} J. H. Silverman.
Wieferich's criterion and the \(abc\)-conjecture.
\emph{J. Number Theory} \textbf{30} (1988), 226--237.
\bibitem{EMW} G. Everest, G. McLaren and T. Ward.
\href{https://arxiv.org/abs/math/0409540}{Primitive divisors of
elliptic divisibility sequences}. arXiv:math/0409540v2, 2006.
\bibitem{MilneCFT} J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Class Field Theory}.
Version 4.03, 2020, Chapter V.
\bibitem{Cheb51} J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{Algebraic Number Theory}.
Chapters 7--8, inertia groups and the Chebotarev density theorem.
\end{thebibliography}
\endgroup
\end{document}